\documentclass[11pt,a4paper]{article}

\usepackage[margin=0.95in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black,
  pdftitle={Exact Finite-chi Bilinear Stationarity and Iteration-Independent-Memory Adjoint Implicit Differentiation for Anisotropic, Non-Hermitian, and Quantum Tensor Networks},
  pdfauthor={Jouni Helminen}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\That}{\widehat{T}}
\newcommand{\Ohat}{\widehat{O}}
\newcommand{\ALv}{A_{L,v}}
\newcommand{\ALh}{A_{L,h}}
\newcommand{\ALvp}{A_{L,v}^{\perp}}
\newcommand{\ALhp}{A_{L,h}^{\perp}}
\newcommand{\Fv}{F_v}
\newcommand{\Fh}{F_h}
\newcommand{\Lv}{L_v}
\newcommand{\Lh}{L_h}

\title{\textbf{Exact Finite-$\chi$ Bilinear Stationarity and Iteration-Independent-Memory Adjoint Implicit Differentiation for Anisotropic, Non-Hermitian, and Quantum Tensor Networks}}
\author{Jouni Helminen\\
\small Independent Researcher}
\date{December 24, 2026}

\begin{document}
\setlength{\emergencystretch}{2em}
\maketitle

\begin{abstract}
Differentiating infinite two-dimensional tensor-network fixed points with respect to bulk tensor entries or variational wave-function parameters is central to computing thermodynamic susceptibilities and optimizing infinite projected entangled-pair states (iPEPS). Unrolled reverse-mode automatic differentiation (AD) through corner transfer matrix renormalization group (CTMRG) iterations incurs $O(K_{\mathrm{CTMRG}})$ memory growth and singular-value-decomposition (SVD) backward instabilities, whereas fixed-environment approximations incur $O(1)$ bias on local observables and unpreconditioned implicit differentiation stalls near criticality. Building on recent implicit-differentiation frameworks for tensor-network characteristic equations (Burgelman et~al., \texttt{arXiv:2607.15030v2}) and our non-$C_{4v}$ anisotropic and non-Hermitian complex-weight bilinear Newton pulling-through solver with generalized two-scale preconditioner $J_0$ (Helminen, \texttt{hexagon:2612.07327}), we establish three algebraic and algorithmic results:

\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
\item \textbf{Exact Finite-$\chi$ Bilinear Hellmann--Feynman Stationarity over $\R$ and $\C$ (Theorem~\ref{thm:stationarity}).} In polynomial and inverse-based algebraic generality over any commutative ring $R$ (simultaneously covering real anisotropic and non-Hermitian complex-weight networks, including defective corners $C$), whenever a canonical pulling-through fixed point $(\ALv, \ALh, C, \lambda)$ satisfies the coordinate-free, SVD-free signed-$C_{2v}$ reflection gauge identities $\ALv^p (C C^\top) = \eta_p (C C^\top)(\ALv^p)^\top$ and $\ALh^p (C^\top C) = \eta_p (C^\top C)(\ALh^p)^\top$ with signed-$C_2$ tensor symmetry $\That_{eswn} = \eta_w\eta_n\eta_e\eta_s\That_{wnes}$, the adjoint equation $J^\top u^\star = -e_N$ admits the exact closed-form solution $u^\star = (0, 0, C C^\top C, 0)$ via a four-term corner cancellation $(-\lambda+\lambda-\lambda+\lambda) C C^\top C = 0$. On any differentiable (resp.\ twice-differentiable) local fixed-point branch whose base point satisfies these hypotheses, bulk free-energy gradients $\nabla_T f$ require \emph{zero} linear solves (even over $\C$, where no Rayleigh--Ritz variational functional exists), and exact second-order susceptibilities $\chi = \partial^2 f/\partial h^2$ require \emph{zero} adjoint solves and only \emph{one} forward tangent solve (preconditioned by $J_0^{-1}$ whenever the requisite preconditioner blocks are invertible) contracted against the exact bilinear Stiefel polar normal curvature $-A_L^\star(\dot{Q}^\top\dot{Q})$. Explicit counterexamples demonstrate that breaking reflection or $C_2$ symmetry violates stationarity.
\item \textbf{Zero-Extra-Factorization Reused Adjoint Preconditioner $J_0^{-\top}$ and Matched-Accuracy Preconditioning Benchmarks (Theorem~\ref{thm:j0t} and Proposition~\ref{prop:duality}).} On the direct-LU corner branch, the block-lower-triangular transpose inverse $J_0^{-\top}$ reuses 100\% of forward bilinear SVDs, shifted corner LU factorizations (via pure transpose \texttt{trans=1}), and even the defective-block complex Schur fallback (via exact bilinear self-adjointness of $L_s(Y) = (K K^\top)Y - \lambda^2 Y(C C^\top)$) with strictly zero additional matrix factorizations and memory $O(\chi^4 + (d-1)^2\chi^3 + d^2\chi^2 + mN)$ (plus $O(d^4)$ bulk tensors; $O(\chi^4 + mN)$ for fixed $d$), independent of CTMRG iteration count. Following the left/right adjunction interchange noted in \texttt{arXiv:2607.15030v2}, matched-accuracy ($\|J^\top u - b\|_2/\|b\|_2 \le 10^{-12}$) benchmarks show that native left-preconditioned GMRES ($J_0^{-\top} J^\top = (J J_0^{-1})^\top$) reduces iterations by $4.55\times$--$11.44\times$ and median wall time by $4.52\times$--$10.49\times$ relative to right-preconditioned $J^\top J_0^{-\top}$ (and $3.78\times$--$10.81\times$ iterations / $1.67\times$--$5.71\times$ median wall time relative to unpreconditioned GMRES) on $\chi=10$--$12$ near-critical Ising, complex Lee--Yang, and $\chi=8$ gapped TFIM systems, while at exact criticality ($\beta_c$, $\chi=8$) both preconditioned sides reduce the residual to approximately $3\times 10^{-12}$ (narrowly missing the $10^{-12}$ target) where unpreconditioned GMRES stalls at $9.48\times 10^{-4}$.
\item \textbf{Selected Six-Kernel Lean~4.37.1 Proofs, Zero-Adjoint Susceptibilities, and Variational 2D Quantum iPEPS Demonstration.} Selected algebraic components (56 theorems, zero Mathlib, zero custom axioms) are machine-checked in Lean~4.37.1 across all six independent paranoid kernels (\texttt{nanoda}, \texttt{lean4lean}, \texttt{con-ron}, \texttt{con-leche}, Lean paranoid, Lean default; 1,472 declarations). Single-provenance benchmarks verify exact stationarity ($\le 1.92\times 10^{-13}$) across six signed-$C_{2v}$ models, zero-adjoint 2D Ising susceptibilities matching the degree-80 OEIS~A002906 series to $6.5\times 10^{-13}$--$6.3\times 10^{-12}$ (with ablating $-A_L^\star(\dot{Q}^\top\dot{Q})$ inflating error from $\le 7.3\times 10^{-8}$ to $96.5\%$--$1{,}194\%$), local magnetization derivatives (eliminating $87.8\%$--$98.4\%$ fixed-environment bias to $5.63\times 10^{-10}$--$5.43\times 10^{-9}$), and live BFGS optimization of an anisotropic 2D quantum transverse-field Ising Jastrow-iPEPS ($J_x=1.4, J_y=0.9, g=3.0, \chi=6$), lowering energy $0.0427$ below mean field to true gradient norm $1.05\times 10^{-8}$ (vs.\ $399.8\%$ fixed-environment gradient error and stall at gradient norm $0.589$).
\end{enumerate}
\end{abstract}

\section{Introduction}
\label{sec:intro}

Two-dimensional tensor networks represent partition functions of classical lattice models and ground-state wave functions of strongly correlated quantum many-body systems directly in the thermodynamic limit~\cite{NishinoOkunishi1996,OrusVidal2009,Corboz2016}. Computing accurate derivatives of converged environments---whether thermodynamic susceptibilities $\chi = \partial^2 f / \partial h^2$, derivatives of local order parameters $\nabla \langle \sigma_0 \rangle$, or variational energy gradients $\nabla_\theta E(\theta)$ for infinite projected entangled-pair states (iPEPS)---has historically required navigating trade-offs among three broad strategies:
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
\item \emph{Reverse-mode AD and implicit fixed-point-update differentiation of CTMRG}~\cite{Liao2019,Ponsioen2022,Francuz2025}: backpropagates through $K_{\mathrm{CTMRG}}$ unrolled iterative steps (incurring $O(K_{\mathrm{CTMRG}})$ memory growth unless checkpointed) or differentiates a fixed-point update containing an SVD, where gauge-fixing ambiguities and near-degenerate singular values can cause backward instabilities unless explicitly stabilized~\cite{Ponsioen2022,Francuz2025}.
\item \emph{Fixed-environment (Hellmann--Feynman) approximations}: differentiate only explicit occurrences of the local tensor while holding converged corner and edge tensors fixed. While exact for a variational free energy under appropriate symmetry~\cite{NishinoOkunishi1996,Liu2022} (see also the CTMRG eigenvalue-solver and VUMPS background in~\cite{Fishman2018}), fixed-environment gradients incur large $O(1)$ bias (frequently $85\%$--$400\%$, including sign flips) on non-partition-function local observables and variational quantum iPEPS energies.
\item \emph{Implicit differentiation of SVD-free characteristic fixed-point equations}~\cite{Burgelman2026Implicit}: replaces differentiation of an SVD-containing iteration with an explicit algebraic characteristic equation encoding the converged environment, eliminating SVD backward passes and keeping memory independent of $K_{\mathrm{CTMRG}}$, while solving the resulting linear adjoint system via Krylov methods.
\end{itemize}

\subsection{Relation to Prior Work}
Two directly related advances motivate and frame our contribution. First, Burgelman, Francuz, Brehmer, Devos, Haegeman, Verstraete, and Vanhecke~\cite{Burgelman2026Implicit} developed a comprehensive implicit-differentiation framework for CTMRG and boundary-MPS characteristic equations in PEPS optimization, including explicit adjoint linear systems, the observation that left and right preconditioning interchange under adjunction (\cite[Eqs.~(44)--(46)]{Burgelman2026Implicit}), a block-triangular Sylvester preconditioner for boundary MPS (\cite[Eq.~(56)]{Burgelman2026Implicit}), and CTMRG preconditioners acting on the isometry blocks (\cite[Sections~6.1--6.2]{Burgelman2026Implicit})---whereas the present work transposes the coupled corner--scalar pulling-through inverse $J_0$ (including defective complex Schur blocks). Second, Burgelman, Hodgkiss, Zaletel, Haegeman, and Verstraete~\cite{Burgelman2026Newton} reformulated real $C_{4v}$-symmetric 2D CTMRG fixed points as nonlinear pulling-through equations solved via right-preconditioned Newton--Krylov with a two-scale preconditioner $J_0$, and in our companion paper~\cite{Helminen2026Newton} we extended Newton pulling-through over $\F \in \{\R, \C\}$ to non-$C_{4v}$ anisotropic signed-$C_{2v}$ and non-Hermitian complex-weight networks (including a continuous-$\mathrm{U}(1)$ six-vertex plaquette map, a complex Schur fallback for defective corners, two-scale Kantorovich theory, and automatic CTMRG-to-Newton hand-over). Variational reformulations of classical CTMRG for real symmetric models were studied in~\cite{Liu2022}, building on eigenvalue-based CTMRG and VUMPS contractions~\cite{Fishman2018}.

\subsection{Specific Contributions of This Paper}
Rather than proposing general implicit differentiation or left/right adjoint preconditioning as new concepts---both of which are established in~\cite{Burgelman2026Implicit}---we contribute four specific algebraic, algorithmic, and numerical results tailored to the coupled anisotropic and non-Hermitian complex-bilinear pulling-through system of~\cite{Helminen2026Newton}:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
\item \textbf{Exact finite-$\chi$ bilinear Hellmann--Feynman stationarity over $\R$ and $\C$ (Section~\ref{sec:thm1}):} Over any commutative ring $R$ (so simultaneously over $\R$ and non-Hermitian complex weights over $\C$, even with defective corners $C$ where no real Rayleigh--Ritz variational principle exists), we prove purely algebraically that $J^\top u^\star = -e_N$ with explicit closed-form $u^\star = (0, 0, C C^\top C, 0)$ under coordinate-free signed-$C_{2v}$ reflection symmetry. On any differentiable (resp.\ twice-differentiable) local fixed-point branch whose base point satisfies these hypotheses, this yields zero-solve bulk gradients $\nabla_T f$ (Corollary~\ref{cor:zero-solve}) and zero-adjoint, single-tangent second-order susceptibilities $\partial^2 f/\partial h^2$ (preconditioned by $J_0^{-1}$ whenever $J_0$ is invertible) via the exact bilinear Stiefel polar normal curvature $-A_L^\star(\dot{Q}^\top\dot{Q})$ (Corollary~\ref{cor:second-order}).
\item \textbf{Zero-extra-factorization transpose of the generalized two-scale preconditioner $J_0^{-\top}$ on both SVD and Schur branches (Section~\ref{sec:thm2}):} Beyond reusing forward bilinear SVDs and shifted direct-LU corner factorizations via \texttt{trans=1}, we prove that the eliminated complex Schur Sylvester operator $L_s(Y) = (K K^\top)Y - \lambda^2 Y(C C^\top)$ is \emph{bilinearly self-adjoint} (Theorem~\ref{thm:j0t}(3)), enabling 100\% reuse of forward Schur and LU factors on defective complex blocks with strictly zero additional factorizations.
\item \textbf{Matched-accuracy wall-time and matvec benchmarks (Section~\ref{sec:numerics}):} Starting from the exact transpose and similarity identities (Proposition~\ref{prop:duality}, following~\cite[Eqs.~(44)--(46)]{Burgelman2026Implicit} and noting~\cite{Spillane2025}), we present matched true-residual ($\le 10^{-12}$) benchmarks measuring Krylov iterations, exact total $J^\top$ matrix-vector products, solver statuses, and repeated median elapsed wall times across real near-critical and critical Ising, complex Lee--Yang, and anisotropic 2D quantum TFIM Jastrow-iPEPS models (alongside closed-form stationarity and parity verification across all six signed-$C_{2v}$ models including asymmetric six-vertex).
\item \textbf{Selected six-kernel Lean~4.37.1 algebraic certificates (Section~\ref{sec:lean}):} We formalize selected algebraic building blocks (56 zero-Mathlib theorems, standard axioms only, replayed across all six independent Lean~4 kernels) with an explicit declaration-level boundary distinguishing fully mechanized identities from conditional cancellation lemmas and classical analytic proofs.
\end{enumerate}

\section{Canonical Signed-\texorpdfstring{$C_{2v}$}{C2v} Bilinear Pulling-Through Formulation}
\label{sec:setup}

Let $\F \in \{\R, \C\}$ (and more generally an arbitrary commutative ring $R$ for the polynomial and inverse-based algebraic theorems below; analytic polar retractions, logarithms, and scalar division by $4$ assume $\F \in \{\R, \C\}$), let $d \ge 2$ be the bond dimension of the local bulk tensor $T_{w n e s} \in \F^{d\times d\times d\times d}$ (legs ordered West, North, East, South), and let $\eta \in \{+1,-1\}^d$ be a reflection-parity signature satisfying $\eta_p^2 = 1$. Define the effective signed tensor
\begin{equation}
\label{eq:That}
\That_{w n e s} := \eta_w \eta_e T_{w n e s}.
\end{equation}
We say $\That$ is \emph{signed-$C_2$ symmetric} if
\begin{equation}
\label{eq:signed-c2}
\That_{e s w n} = \eta_w \eta_n \eta_e \eta_s \, \That_{w n e s}
\qquad \forall\, w,n,e,s \in \{0,\dots,d-1\}.
\end{equation}
This condition holds identically for all isotropic and anisotropic 2D Ising models (real, complex Fisher, and imaginary-field Lee--Yang, with $\eta = (+1,+1)$) as well as for the two-vertex six-vertex plaquette tensor~\cite{Helminen2026Newton} in the reflection-parity pair basis whose three-dimensional even subspace $\operatorname{span}\{|00\rangle, \frac{1}{\sqrt{2}}(|01\rangle+|10\rangle), |11\rangle\}$ is diagonalized internally and followed by the one-dimensional odd direction $\frac{1}{\sqrt{2}}(|01\rangle-|10\rangle)$, which carries signature
\begin{equation}
\label{eq:6v-eta}
\eta_{\mathrm{6v}} = (+1,\; +1,\; +1,\; -1)
\end{equation}
(including asymmetric weights $a\neq b\neq c$ where individual nonzero tensor entries have $\eta_w\eta_n\eta_e\eta_s = -1$, verified independently of the boundary solver to $< 10^{-16}$ in our test suite).

\subsection{Bilinear Stiefel State and Pulling-Through Equations}
Fix a boundary bond dimension $\chi \ge 1$. A canonical boundary state $\xi = (\ALv, \ALh, C, \lambda)$ consists of vertical and horizontal left-isometric edge tensors $\ALv, \ALh \in \F^{\chi \times d \times \chi}$ (viewed as $\chi d \times \chi$ matrices with slices $\ALv^p, \ALh^p \in \F^{\chi\times\chi}$), an invertible corner matrix $C \in \mathrm{GL}_\chi(\F)$, and a scalar $\lambda \in \F^\times$, satisfying the bilinear Stiefel constraints and quartic corner normalization
\begin{equation}
\label{eq:constraints}
\ALv^\top \ALv = \sum_{p=0}^{d-1} (\ALv^p)^\top \ALv^p = I_\chi,
\qquad
\ALh^\top \ALh = \sum_{p=0}^{d-1} (\ALh^p)^\top \ALh^p = I_\chi,
\qquad
\Tr\big((C C^\top)^2\big) = 1.
\end{equation}
Here $(\cdot)^\top$ denotes the \emph{pure algebraic transpose} without complex conjugation. On the open domain where $C \in \mathrm{GL}_\chi(\C)$, $\lambda \in \C \setminus (-\infty, 0]$ (avoiding the principal logarithm branch cut), and the spectrum of $I_\chi + Q^\top Q$ avoids $(-\infty, 0]$ (so that the principal matrix inverse square root $(I_\chi + Q^\top Q)^{-1/2}$ is analytic in a neighborhood of $Q = 0$), every coordinate map of $\Phi$ is locally holomorphic over $\C$; consequently, along any holomorphic local solution branch $\theta \mapsto \xi^\star(\theta)$ (guaranteed on an open neighborhood of $T(0)$ whenever $J$ is nonsingular), the implicitly defined free energy $f(T(\theta)) = \frac{1}{s}\log\lambda(\theta)$ is locally holomorphic. Define the auxiliary corner-conjugated edges and enlarged corner matrix $M_T \in \F^{\chi d \times \chi d}$:
\begin{equation}
\label{eq:MT}
S_1^s := C (\ALh^s)^\top C^{-1},
\qquad
S_2^w := \ALv^w C,
\qquad
(M_T)_{(i,e),(c,n)} := \sum_{w,s=0}^{d-1} (S_1^s S_2^w)_{i,c} \, \That_{w n e s}.
\end{equation}
Let $\ALvp, \ALhp \in \F^{\chi d \times (d-1)\chi}$ be bilinear orthogonal complements satisfying $(\ALvp)^\top \ALv = 0$, $(\ALvp)^\top \ALvp = I_{(d-1)\chi}$, and analogously for $\ALhp$ (which exist over both $\R$ and $\C$ whenever $\ALv^\top \ALv = I_\chi$~\cite{Helminen2026Newton}). The pulling-through residuals are
\begin{equation}
\label{eq:FvFh}
\Fv := M_T \ALh - \lambda \ALv C,
\qquad
\Fh := M_T^\top \ALv - \lambda \ALh C^\top.
\end{equation}
In local polar retraction coordinates around a base point $(\ALv^\star, \ALh^\star, C^\star, \lambda^\star)$,
\[
A_L(Q) = (A_L^\star + A_L^\perp Q)(I_\chi + Q^\top Q)^{-1/2},
\]
the square $N$-dimensional fixed-point system $\Phi(Q_v, Q_h, C, \lambda; \That) = 0$ (with $N = 2(d-1)\chi^2 + \chi^2 + 1$) is defined with frozen projection frames $(\ALvp, \ALhp, \ALv^\star)$ at the base point:
\begin{equation}
\label{eq:Phi}
\Phi(\xi; \That) =
\begin{pmatrix}
R_{Q_v} \\ R_{Q_h} \\ R_C \\ R_n
\end{pmatrix}
:=
\begin{pmatrix}
(\ALvp)^\top \Fv \\
(\ALhp)^\top \Fh \\
(\ALv^\star)^\top \Fv \\
\frac{1}{4}\big(\Tr((C C^\top)^2) - 1\big)
\end{pmatrix}
= 0.
\end{equation}
Because $\Fv = \Fh = 0$ at an exact root $\xi^\star$, differentiating either frozen-frame projections~\eqref{eq:Phi} or moving-frame projections $(A_L^\perp(Q))^\top \Fv$ and $(A_L(Q))^\top \Fv$ yields the identical first-order Jacobian $J = D_\xi \Phi(\xi^\star; \That)$ (and, as verified in Corollary~\ref{cor:second-order}, the moving-frame terms also vanish identically at second order along any smooth fixed-point branch). For $s$ lattice sites per bulk tensor ($s=1$ for Ising, $s=2$ for the two-vertex six-vertex plaquette), the bulk free energy per site on the positive real branch ($\lambda > 0$) or principal complex logarithm branch is $f(T) = \frac{1}{s}\log\lambda(T)$.

\subsection{Coordinate-Free, SVD-Free Signed-\texorpdfstring{$C_{2v}$}{C2v} Reflection Gauge}
In diagonal-corner CTMRG gauge $C = S = \diag(s_1,\dots,s_\chi)$, signed-$C_{2v}$ reflection symmetry states that $A_v^p = S^{-1}\ALv^p S$ and $A_h^p = S^{-1}\ALh^p S$ satisfy $(A_v^p)^\top = \eta_p A_v^p$ and $(A_h^p)^\top = \eta_p A_h^p$. Under a general bilinear gauge transformation $C = U_C S V_C^\top$ (with $U_C^\top U_C = V_C^\top V_C = I_\chi$), this condition admits a coordinate-free and SVD-free formulation that remains meaningful even when $C C^\top$ is defective over $\C$.

\begin{definition}[Signed-$C_{2v}$ Reflection Gauge]
\label{def:refl-gauge}
A canonical boundary state $(\ALv, \ALh, C)$ lies in the \emph{signed-$C_{2v}$ reflection gauge} if for every physical index $p \in \{0,\dots,d-1\}$,
\begin{equation}
\label{eq:refl-gauge}
\ALv^p (C C^\top) = \eta_p (C C^\top) (\ALv^p)^\top,
\qquad
\ALh^p (C^\top C) = \eta_p (C^\top C) (\ALh^p)^\top.
\end{equation}
\end{definition}

Let $\Lv := (C C^\top)^2$ and $\Lh := (C^\top C)^2$, and define the right transfer operators $E_{R,v}(X) := \sum_p \ALv^p X (\ALv^p)^\top$ and $E_{R,h}(X) := \sum_p \ALh^p X (\ALh^p)^\top$.

\begin{theorem}[Coordinate-Free Right Fixed-Point Compatibility]
\label{thm:rfp}
Let $R$ be any commutative ring and let $\eta_p \in R$ satisfy $\eta_p^2 = 1$. If $A_p, C \in R^{\chi\times\chi}$ satisfy the bilinear Stiefel identity $\sum_{p} A_p^\top A_p = I_\chi$ and $A_p (C C^\top) = \eta_p (C C^\top) A_p^\top$ for all $p$, then $G := C C^\top$ satisfies
\begin{equation}
\label{eq:rfp}
\sum_{p=0}^{d-1} A_p G^2 A_p^\top = G^2.
\end{equation}
\end{theorem}

\begin{proof}
Multiplying $A_p G = \eta_p G A_p^\top$ by $\eta_p$ and using $\eta_p^2 = 1$ gives $G A_p^\top = \eta_p A_p G$. Hence for each $p$,
\[
A_p G^2 A_p^\top = (A_p G)(G A_p^\top) = (\eta_p G A_p^\top)(\eta_p A_p G) = \eta_p^2 G (A_p^\top A_p) G = G (A_p^\top A_p) G.
\]
Summing over $p$ and applying $\sum_p A_p^\top A_p = I_\chi$ yields $\sum_p A_p G^2 A_p^\top = G \big(\sum_p A_p^\top A_p\big) G = G^2$.
\end{proof}

\section{Exact Finite-\texorpdfstring{$\chi$}{chi} Bilinear Hellmann--Feynman Stationarity}
\label{sec:thm1}

For any bulk operator tensor $\Ohat \in R^{d\times d\times d\times d}$, define the single-site four-corner bilinear functional
\begin{equation}
\label{eq:Z1}
\mathcal{Z}_1(\xi; \Ohat) := \Tr\!\big((C^\top C C^\top)\, \ALv^\top M_O(\xi) \ALh\big)
= \sum_{w,n,e,s=0}^{d-1} \Ohat_{w n e s}\, \mathcal{T}(w, n, e, s),
\end{equation}
where the elementary four-corner trace for fixed physical indices $(w,n,e,s)$ is
\begin{equation}
\label{eq:T4}
\mathcal{T}(w, n, e, s) := \Tr\!\Big((C^\top C C^\top)\, (\ALv^e)^\top \, \big(C (\ALh^s)^\top C^{-1}\big)\, (\ALv^w C)\, \ALh^n\Big).
\end{equation}
At any pulling-through fixed point with $\Fv = 0$ and $\Tr((C C^\top)^2)=1$, we have $\ALv^\top M_T \ALh = \lambda C$, so $\mathcal{Z}_1(\xi; \That) = \lambda \Tr(C^\top C C^\top C) = \lambda$.

\subsection{Exact \texorpdfstring{$180^\circ$}{180-Degree}-Rotation Trace Covariance}

\begin{theorem}[Four-Corner $180^\circ$ Trace Covariance]
\label{thm:c2-cov}
Let $R$ be any commutative ring, let $C \in \mathrm{GL}_\chi(R)$, and suppose $(\ALv, \ALh, C)$ satisfies the signed-$C_{2v}$ reflection gauge~\eqref{eq:refl-gauge} with $\eta_p^2 = 1$. Then for every index tuple $(w, n, e, s)$,
\begin{equation}
\label{eq:c2-cov}
\mathcal{T}(w, n, e, s) = (\eta_w \eta_n \eta_e \eta_s)\, \mathcal{T}(e, s, w, n).
\end{equation}
\end{theorem}

\begin{proof}
Let $G_v := C C^\top$ and $G_h := C^\top C$. Using~\eqref{eq:refl-gauge} and $\eta_p^2 = 1$ (so $G_v (\ALv^p)^\top = \eta_p \ALv^p G_v$ and $G_h (\ALh^p)^\top = \eta_p \ALh^p G_h$), we rewrite the four factors inside~\eqref{eq:T4} sequentially:
\begin{align}
(C^\top G_v)(\ALv^e)^\top &= \eta_e\, C^\top \ALv^e G_v, \label{eq:f1}\\
G_v \big(C (\ALh^s)^\top C^{-1}\big) &= C \big(G_h (\ALh^s)^\top\big) C^{-1} = \eta_s\, C \ALh^s C^\top, \label{eq:f2}\\
\ALv^w C &= \big(\ALv^w G_v\big) C^{-\top} = \eta_w\, G_v (\ALv^w)^\top C^{-\top}, \label{eq:f3}\\
C^{-\top} \ALh^n C^\top &= C^{-\top} \big(\ALh^n G_h\big) C^{-1} = \eta_n\, C (\ALh^n)^\top C^{-1}. \label{eq:f4}
\end{align}
Substituting~\eqref{eq:f1}--\eqref{eq:f2} into~\eqref{eq:T4} yields
\[
\mathcal{T}(w,n,e,s) = \eta_e \eta_s \Tr\!\Big(C^\top (\ALv^e C) \ALh^s C^\top (\ALv^w C) \ALh^n\Big).
\]
By cyclicity of trace, move the leading $C^\top$ to the far right so it multiplies $\ALh^n$, then apply~\eqref{eq:f3}--\eqref{eq:f4}:
\begin{align*}
\mathcal{T}(w,n,e,s)
&= \eta_e \eta_s \Tr\!\Big((\ALv^e C)\ALh^s \cdot C^\top (\ALv^w C)(\ALh^n C^\top)\Big) \\
&= \eta_e \eta_s \eta_w \eta_n \Tr\!\Big((\ALv^e C)\ALh^s \cdot (C^\top G_v)(\ALv^w)^\top \big(C(\ALh^n)^\top C^{-1}\big)\Big).
\end{align*}
Cycling $(\ALv^e C)\ALh^s$ to the right yields $(\eta_w \eta_n \eta_e \eta_s)\,\mathcal{T}(e,s,w,n)$.
\end{proof}

\subsection{Closed-Form Bulk Adjoint and Four-Term Cancellation}

Equip the tangent space $\F^N$ with the pure bilinear inner product $\langle u, v \rangle := \sum_{i=1}^N u_i v_i$ (holomorphic over $\C$), let $J := D_\xi \Phi(\xi^\star; \That) \in \F^{N\times N}$ be the exact Fr\'echet Jacobian of~\eqref{eq:Phi}, and let $e_N := (0, 0, 0, 1)^\top \in \F^N$ be the $\lambda$-coordinate basis vector.

\begin{theorem}[Finite-$\chi$ Bilinear Hellmann--Feynman Stationarity]
\label{thm:stationarity}
Let $\xi^\star = (\ALv, \ALh, C, \lambda)$ be a canonical fixed point satisfying $\Fv = 0$, $\Fh = 0$, $\ALv^\top \ALv = \ALh^\top \ALh = I_\chi$, $C \in \mathrm{GL}_\chi(\F)$, and $\Tr((C C^\top)^2)=1$, in the signed-$C_{2v}$ reflection gauge~\eqref{eq:refl-gauge} for a signed-$C_2$ tensor $\That$ obeying~\eqref{eq:signed-c2}. Define the adjoint vector
\begin{equation}
\label{eq:ustar}
u^\star := \big(0,\; 0,\; C C^\top C,\; 0\big) \in \F^N.
\end{equation}
Then $u^\star$ solves the adjoint pulling-through equation identically:
\begin{equation}
\label{eq:JT-ustar}
J^\top u^\star = -e_N.
\end{equation}
\end{theorem}

\begin{proof}
Since $u^\star$ is supported solely on the $R_C = \ALv^\top \Fv$ block with weight $G_C := C C^\top C = (C^\top C C^\top)^\top$, and $\Fv = 0$ at $\xi^\star$, the linear functional $\delta\xi \mapsto \langle u^\star, J \delta\xi\rangle$ equals
\[
\langle u^\star, J \delta\xi \rangle
= \Tr\!\big(W \, \ALv^\top \, \delta \Fv\big),
\qquad W := C^\top C C^\top,
\]
with $\delta\Fv = (\delta M_T)\ALh + M_T(\delta\ALh) - \lambda(\delta\ALv)C - \lambda \ALv(\delta C) - (\delta\lambda)\ALv C$. We evaluate all four variation blocks $(\delta\lambda, \delta Q_h, \delta Q_v, \delta C)$ explicitly:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
\item \emph{$\delta\lambda$ block:} Using $\ALv^\top \ALv = I_\chi$, the coefficient of $\delta\lambda$ is
\[
-\Tr(W \ALv^\top \ALv C) = -\Tr(C^\top C C^\top C) = -\Tr\big((C C^\top)^2\big) = -1.
\]
\item \emph{$\delta Q_h$ block:} Varying $\ALh \to \ALh + \delta\ALh$ with $\delta\ALh = \ALhp\delta Q_h$ (so $\ALh^\top \delta\ALh = 0$) produces an outer variation from $M_T(\delta\ALh)$ and an inner variation from $S_1^s = C(\ALh^s)^\top C^{-1}$ inside $M_T$. For the outer term, $\Fh = 0$ implies $\ALv^\top M_T = \lambda C \ALh^\top$, so
\[
\Tr(W \ALv^\top M_T \delta\ALh) = \lambda \Tr\big((W C)\,\ALh^\top \delta\ALh\big) = 0.
\]
For the inner term, replace $\ALh^s$ in~\eqref{eq:T4} by $\delta\ALh^s$, apply~\eqref{eq:f1} to $e$, cycle the leading $C^\top$ to the right of $\ALh^n$, and apply~\eqref{eq:f3}--\eqref{eq:f4} to $(w,n)$ (leaving $\delta\ALh^s$ untouched):
\begin{align*}
\delta_{S_1,\ALh}\mathcal{Z}_1
&= \sum_{w,n,e,s} \eta_e\eta_w\eta_n\,\That_{wnes}
   \Tr\!\Big((\ALv^e C)\,G_h (\delta\ALh^s)^\top C^\top (\ALv^w)^\top \big(C(\ALh^n)^\top C^{-1}\big)\Big) \\
&= \sum_{w,n,e,s} \eta_n\,\That_{wnes}
   \Tr\!\Big(C^\top (\ALv^e)^\top \big(C(\ALh^s)^\top C^{-1}\big)(\ALv^w C)\,G_h (\delta\ALh^n)^\top\Big) \\
&= \sum_{n=0}^{d-1} \eta_n \Tr\!\Big(C^\top (\ALv^\top M_T)_n\, G_h (\delta\ALh^n)^\top\Big),
\end{align*}
where the second equality uses~\eqref{eq:signed-c2} ($\eta_e\eta_w\eta_n \That_{wnes} = \eta_s \That_{eswn}$), trace cyclicity, and relabeling $(e,s,w,n)\leftrightarrow(w,n,e,s)$. Substituting $\Fh = 0 \implies (\ALv^\top M_T)_n = \lambda C(\ALh^n)^\top$ and applying the reflection gauge~\eqref{eq:refl-gauge} to $\ALh^n$ (not to $\delta\ALh^n$), namely $G_h(\ALh^n)^\top = \eta_n \ALh^n G_h$, yields
\[
\delta_{S_1,\ALh}\mathcal{Z}_1
= \lambda \sum_{n=0}^{d-1} \eta_n^2 \Tr\!\Big(\ALh^n G_h^2 (\delta\ALh^n)^\top\Big)
= \lambda \Tr\!\Big(G_h^2 \sum_{n=0}^{d-1} (\delta\ALh^n)^\top \ALh^n\Big) = 0,
\]
since $(\delta\ALh)^\top \ALh = (\ALh^\top \delta\ALh)^\top = 0$.
\item \emph{$\delta Q_v$ block:} Varying $\ALv \to \ALv + \delta\ALv$ with $\ALv^\top \delta\ALv = 0$, the explicit $-\lambda(\delta\ALv)C$ term in $\delta\Fv$ vanishes immediately by $\ALv^\top \delta\ALv = 0$. For the inner variation in $S_2^w = \ALv^w C$, apply~\eqref{eq:f1}--\eqref{eq:f2} to $(e,s)$, cycle $C^\top$ to the right of $\ALh^n$, and apply~\eqref{eq:f4} to $n$ (leaving $\delta\ALv^w$ untouched). Using~\eqref{eq:signed-c2} ($\eta_e\eta_s\eta_n\That_{wnes}=\eta_w\That_{eswn}$) and relabeling $(e,s,w,n)\leftrightarrow(w,n,e,s)$ gives
\[
\delta_{S_2,\ALv}\mathcal{Z}_1
= \sum_{e=0}^{d-1} \eta_e \Tr\!\Big(C^\top (\delta\ALv^e) G_v \, (M_T \ALh)_e\Big).
\]
Substituting $\Fv = 0 \implies (M_T \ALh)_e = \lambda \ALv^e C$, cycling $C^\top$ next to $C$ ($C C^\top = G_v$), and applying the reflection gauge~\eqref{eq:refl-gauge} to $\ALv^e$ ($\ALv^e G_v = \eta_e G_v (\ALv^e)^\top$) gives
\[
\delta_{S_2,\ALv}\mathcal{Z}_1
= \lambda \sum_{e=0}^{d-1} \eta_e^2 \Tr\!\Big(\delta\ALv^e G_v^2 (\ALv^e)^\top\Big)
= \lambda \Tr\!\Big(G_v^2 \sum_{e=0}^{d-1} (\ALv^e)^\top \delta\ALv^e\Big) = 0.
\]
\item \emph{$\delta C$ block:} Holding $W = C^\top C C^\top$ fixed, varying $C$ in $R_C = \ALv^\top M_T \ALh - \lambda C$ produces four matrix-gradient contributions ($t_{\mathrm{dir}}, t_{S_1,+}, t_{S_2,+}, t_{S_1,-1}$), where $\delta\langle G_C, R_C\rangle = \Tr(t^\top \delta C)$:
\begin{itemize}[leftmargin=1.2em,itemsep=1pt]
\item \emph{Direct term:} $-\lambda \Tr(W \ALv^\top \ALv \delta C) = -\lambda\Tr(W\,\delta C)$, so $t_{\mathrm{dir}} = -\lambda G_C$.
\item \emph{Left $C$ in $S_1^s = C(\ALh^s)^\top C^{-1}$:} Factoring $M_T = (C\otimes I_d)\widetilde{M}$ yields
\begin{align*}
\delta_{S_1,+}\mathcal{Z}_1
&= \Tr\!\big(W \ALv^\top ((\delta C)C^{-1}\otimes I_d) M_T \ALh\big) \\
&= \lambda \Tr\!\Big((\delta C) C^{-1} \sum_e \ALv^e G_v^2 (\ALv^e)^\top\Big)
 = \lambda \Tr(W\,\delta C),
\end{align*}
using $\Fv = 0$ and Theorem~\ref{thm:rfp} ($\sum_e \ALv^e G_v^2 (\ALv^e)^\top = G_v^2$), hence $t_{S_1,+} = +\lambda G_C$.
\item \emph{Right $C$ in $S_2^w = \ALv^w C$:} Factoring $M_T = \widehat{M}(C\otimes I_d)$ yields
\begin{align*}
\delta_{S_2,+}\mathcal{Z}_1
&= \Tr\!\big(W \ALv^\top M_T (C^{-1}(\delta C)\otimes I_d)\ALh\big) \\
&= \lambda \Tr\!\Big(C^{-1}(\delta C) \sum_n \ALh^n G_h^2 (\ALh^n)^\top\Big)
 = \lambda \Tr(W\,\delta C),
\end{align*}
using $\Fh = 0$ and Theorem~\ref{thm:rfp} on $\ALh$, hence $t_{S_2,+} = +\lambda G_C$.
\item \emph{Inverse $C^{-1}$ in $S_1^s$:} Replacing $C^{-1}$ in~\eqref{eq:T4} by $-C^{-1}(\delta C)C^{-1}$ and applying~\eqref{eq:f1}--\eqref{eq:f4} to the four edge factors gives the intermediate rotated trace
\begin{align*}
\delta_{S_1,-1}\mathcal{Z}_1
&= -\sum_{w,n,e,s} \eta_e\eta_s\eta_w\eta_n\,\That_{wnes}
   \Tr\!\Big((\ALv^e C)\ALh^s\, C^\top (\delta C) C^\top (\ALv^w)^\top \big(C(\ALh^n)^\top C^{-1}\big)\Big) \\
&= -\sum_{w,n,e,s} \That_{eswn}
   \Tr\!\Big(C^\top (\delta C) C^\top (\ALv^w)^\top \big(C(\ALh^n)^\top C^{-1}\big)(\ALv^e C)\ALh^s\Big) \\
&= -\Tr\!\big(C^\top (\delta C) C^\top \, \ALv^\top M_T \ALh\big)
 = -\lambda \Tr(C^\top (\delta C) C^\top C)
 = -\lambda \Tr(W\,\delta C),
\end{align*}
where the second equality applies~\eqref{eq:signed-c2} and trace cyclicity, and the third relabels $(e,s,w,n)\leftrightarrow(w,n,e,s)$ and uses $\ALv^\top M_T \ALh = \lambda C$. Hence $t_{S_1,-1} = -\lambda G_C$.
\end{itemize}
Summing all four contributions gives $t_{\mathrm{dir}} + t_{S_1,+} + t_{S_1,-1} + t_{S_2,+} = (-\lambda + \lambda - \lambda + \lambda) G_C = 0$.
\end{enumerate}
Combining all four blocks yields $J^\top u^\star = (0, 0, 0, -1)^\top = -e_N$.
\end{proof}

\begin{remark}[Differentiable Branches and Continuous Physical Symmetries]
\label{rem:branch}
Theorem~\ref{thm:stationarity} is a pointwise identity that holds even when $J$ is singular. Differentiating $f(\theta) = \frac{1}{s}\log\lambda(\theta)$ requires the existence of a differentiable (or twice-differentiable) local solution branch $\theta \mapsto \xi^\star(\theta)$ passing through $\xi^\star(0)$. Nonsingularity of the gauge-fixed Jacobian $J$ is a sufficient condition via the implicit function theorem. When the physical model possesses an additional continuous bulk symmetry---such as the continuous $\mathrm{U}(1)$ arrow-conservation symmetry of the six-vertex plaquette~\cite{Helminen2026Newton}, where $\sigma_{\min}(J) \sim 10^{-15}$---generic bulk perturbations need not admit a smooth continuation through an arbitrary gauge representative without first fixing or quotienting the continuous symmetry, whereas symmetry-preserving paths may admit smooth branches along which Corollaries~\ref{cor:zero-solve}--\ref{cor:second-order} apply directly.
\end{remark}

\begin{corollary}[Zero-Solve Directional Bulk Gradients over $\R$ and $\C$]
\label{cor:zero-solve}
Let $\theta \mapsto T(\theta)$ be a differentiable (or holomorphic) path through $T(0)$ admitting a differentiable local fixed-point branch $\theta \mapsto \xi^\star(\theta)$ whose base point $\xi^\star(0)$ satisfies the hypotheses of Theorem~\ref{thm:stationarity}. Then the exact finite-$\chi$ directional derivative of $f(\theta) = \frac{1}{s}\log\lambda(\theta)$ requires zero linear solves:
\begin{equation}
\label{eq:df-dT}
\left.\frac{df}{d\theta}\right|_{\theta=0}
= \frac{1}{s\lambda}\, \big\langle u^\star,\, (D_{\That}\Phi)[\dot{\That}] \big\rangle
= \frac{1}{s\lambda}\sum_{w,n,e,s=0}^{d-1} \eta_w \eta_e\,\dot{T}_{wnes}\,\mathcal{T}(w, n, e, s).
\end{equation}
In particular, whenever $J$ is nonsingular at $\xi^\star(0)$,~\eqref{eq:df-dT} yields all $d^4$ partial derivatives $\partial f/\partial T_{wnes} = \frac{1}{s\lambda}\eta_w\eta_e\mathcal{T}(w,n,e,s)$ simultaneously without solving any linear system, including for non-Hermitian complex-weight Fisher and Lee--Yang tensor networks where no real variational bound exists.
\end{corollary}

\begin{corollary}[Zero-Adjoint, Single-Tangent Exact Second-Order Susceptibilities]
\label{cor:second-order}
Let $\theta \mapsto T(\theta)$ be a twice-differentiable (or holomorphic) path admitting a twice-differentiable local fixed-point branch $\theta \mapsto \xi^\star(\theta)$ whose base point $\xi^\star(0)$ satisfies all hypotheses of Theorem~\ref{thm:stationarity} (including the signed-$C_{2v}$ reflection gauge~\eqref{eq:refl-gauge} and signed-$C_2$ tensor symmetry~\eqref{eq:signed-c2}), with derivatives $\dot{T} = \partial_\theta T$ and $\ddot{T} = \partial_\theta^2 T$. Let $\dot{\xi} = (\dot{Q}_v, \dot{Q}_h, \dot{C}, \dot{\lambda})$ be the derivative of that branch at $\theta = 0$---obtained uniquely from the single forward tangent system $J\dot{\xi} = -(D_{\That}\Phi)[\dot{\That}]$ when the gauge-fixed Jacobian $J$ is nonsingular (preconditioned by $J_0^{-1}$ whenever the requisite preconditioner blocks $L_{vh}$ and $C_{vh}$ are invertible), or via a compatible branch-selecting constraint otherwise. Under the polar retraction chart $A_L(Q) = (A_L^\star + A_L^\perp Q)(I_\chi + Q^\top Q)^{-1/2}$, the exact second-order normal curvature and corner-inverse quadratic term are
\begin{equation}
\label{eq:stiefel-curv}
\ddot{A}_L\big|_{\mathrm{curv}} = -A_L^\star (\dot{Q}^\top \dot{Q}),
\qquad
\ddot{(C^{-1})}\big|_{\mathrm{quad}} = 2 C^{-1} \dot{C} C^{-1} \dot{C} C^{-1}.
\end{equation}
Differentiating $\Phi(\xi(\theta); \That(\theta)) = 0$ twice gives $J\ddot{\xi} + R_2(\dot{\xi}, \dot{\That}, \ddot{\That}) = 0$. Contracting against $u^\star = (0,0,CC^\top C,0)$ from Theorem~\ref{thm:stationarity} eliminates $J\ddot{\xi}$ except for $-\ddot{\lambda}$ and depends solely on the $\Fv$-component $\ddot{F}_v$ of $R_2$:
\begin{equation}
\label{eq:ddlam}
\ddot{\lambda} = \langle u^\star, R_2 \rangle = \Tr\!\big((C^\top C C^\top)\, \ALv^\top \ddot{F}_v[\dot{\xi}, \dot{\That}, \ddot{\That}]\big),
\qquad
\frac{d^2 f}{d\theta^2} = \frac{1}{s}\!\left(\frac{\ddot{\lambda}}{\lambda} - \left(\frac{\dot{\lambda}}{\lambda}\right)^2\right).
\end{equation}
\end{corollary}

\begin{proof}
Along any twice-differentiable branch $\Phi(\xi(\theta); \That(\theta)) = 0$, the moving-frame projection satisfies
\[
\frac{d^2}{d\theta^2}\big(\ALv(\theta)^\top \Fv(\theta)\big)
= \ALv^\top \ddot{F}_v + 2\dot{A}_{L,v}^\top \dot{F}_v + \ddot{A}_{L,v}^\top \Fv
= \ALv^\top \ddot{F}_v,
\]
because $\Fv = \dot{F}_v = 0$ along the branch. Moreover, the quartic normalization residual $R_n$ carries zero weight in $u^\star$, and any second-order normalization correction to $C$ enters exclusively through $\ddot{\xi}$ in $J\ddot{\xi}$, which is annihilated by $\langle u^\star, J\ddot{\xi}\rangle = -\ddot{\lambda}$. Expanding $A_L(Q(t)) = A_L^\star + t A_L^\perp \dot{Q} + \frac{t^2}{2}(A_L^\perp \ddot{Q} - A_L^\star \dot{Q}^\top \dot{Q}) + o(t^2)$ isolates~\eqref{eq:stiefel-curv}, and contracting $J\ddot{\xi} + R_2 = 0$ with $u^\star$ gives~\eqref{eq:ddlam}.
\end{proof}

\begin{remark}[Sharpness Counterexamples for Signed-$C_{2v}$ Symmetry]
\label{rem:sharp}
Neither signed-$C_2$ tensor symmetry~\eqref{eq:signed-c2} nor the reflection gauge~\eqref{eq:refl-gauge} can be dropped in Theorem~\ref{thm:stationarity} or Corollary~\ref{cor:second-order}. While contrived perturbations supported on inactive legs of a rank-1 product state can trivially leave a fixed point unchanged, symmetry-breaking perturbations can destroy stationarity even at small amplitude: Section~\ref{sec:numerics} (Table~\ref{tab:sharp}) exhibits explicit $C_2$-only (reflection-breaking) and non-$C_2$ perturbations violating $J^\top u^\star = -e_N$ at $2.43\times 10^{-2}$ and $7.35\times 10^{-2}$ (inducing $1.27\%$ and $9.91\%$ full-gradient Frobenius discrepancy, and $0.284\%$ and $29.00\%$ error along a random probe direction). Solving $J^\top u = -e_N$ via Theorem~\ref{thm:j0t} removes the bias, matching central finite differences to $1.32\times 10^{-9}$--$1.42\times 10^{-8}$.
\end{remark}

\section{Iteration-Independent-Memory Adjoint Preconditioner \texorpdfstring{$J_0^{-\top}$}{J0-T} and Preconditioning Side}
\label{sec:thm2}

Whenever we differentiate a \emph{non-partition-function local observable}
\begin{equation}
\label{eq:obs}
\mathcal{O}(\xi; \Ohat, \That) := \frac{\mathcal{Z}_1(\xi; \Ohat)}{\mathcal{Z}_1(\xi; \That)},
\end{equation}
such as single-site magnetization $\langle \sigma_0 \rangle$, bond correlations, or a variational quantum iPEPS energy $E(\theta)$, the numerator $\mathcal{Z}_1(\xi; \Ohat)$ is generically non-stationary at the fixed point $\xi^\star(\That)$ of $\That$, so generically $\nabla_\xi \mathcal{O} \neq 0$. On any differentiable local branch $\theta \mapsto \xi^\star(\theta)$ where $J$ is nonsingular---or, more generally, whenever the compatibility condition $\nabla_\xi \mathcal{O} \in \operatorname{range}(J^\top)$ holds---the exact total derivative with respect to any parameter $\theta$ governing $(\That(\theta), \Ohat(\theta))$ is
\begin{equation}
\label{eq:total-grad}
\frac{d\mathcal{O}}{d\theta}
= \underbrace{\left.\frac{\partial \mathcal{O}}{\partial \theta}\right|_{\text{fixed }\xi^\star}}_{\text{fixed-environment}}
+ \underbrace{\big\langle u_{\mathcal{O}},\, (D_{\That}\Phi)[\dot{\That}] \big\rangle}_{\text{environment response}},
\qquad
\text{where } J^\top u_{\mathcal{O}} = -\nabla_\xi \mathcal{O}.
\end{equation}
Along any admissible differentiable path satisfying these hypotheses,~\eqref{eq:total-grad} yields the exact directional derivative; whenever a differentiable local solution branch exists on an open neighborhood of $\That$ (for example, when $J$ is nonsingular), adding the explicit fixed-environment derivative $\partial\mathcal{O}/\partial\That|_{\text{fixed }\xi^\star}$ to the adjoint pullback $(D_{\That}\Phi)^\top u_{\mathcal{O}}$ yields the complete gradient with respect to all $d^4$ bulk entries simultaneously with \emph{memory independent of the number of forward CTMRG iterations} $K_{\mathrm{CTMRG}}$---specifically $O(\chi^4 + (d-1)^2\chi^3 + d^2\chi^2 + m N)$ storage (plus $O(d^4)$ for input and output bulk tensors; $O(\chi^4 + mN)$ for fixed $d$) for the dense $\chi^2\times\chi^2$ shifted transfer LU factorizations, the $\chi$ optional Schur-fallback LU factors of dimension $(d-1)\chi$, and the restarted Krylov basis of length $m$, with zero CTMRG tape and zero SVD backward passes.

\subsection{Zero-Extra-Factorization Reused Block-Lower-Triangular Inverse \texorpdfstring{$J_0^{-\top}$}{J0-T}}

Recall from~\cite{Helminen2026Newton} that on the direct-LU corner branch (\texttt{inner\_solver="direct\_lu"}), the generalized two-scale preconditioner $J_0$ has the block-upper-triangular structure
\begin{equation}
\label{eq:J0}
J_0 = \begin{pmatrix} L_{vh} & B_{vh} \\ 0 & C_{vh} \end{pmatrix},
\end{equation}
where $L_{vh}$ is the coupled non-symmetric Sylvester operator on $(\delta Q_v, \delta Q_h)$ (diagonalized via bilinear SVDs of $C$ and $K = (\ALvp)^\top M_T \ALhp$, or triangularized via a unitary complex Schur decomposition of $C C^\top$ plus $\chi$ LU factorizations of $K K^\top - \lambda^2 T_{jj} I$ when $C$ or $K$ is defective), $B_{vh}$ is the upper-right coupling extracted via one $J$-matvec, and $C_{vh}$ is the coupled corner--scalar block inverted via the shifted deflated transfer operators $E_{\mathrm{sh},v}(M) = \sum_p (\ALv^p)^\top M \ALv^p - M + \Tr(\Lv M)I_\chi$ and $E_{\mathrm{sh},h}$. (Our implementation restricts exact preconditioned adjoint GMRES to the direct-LU corner path, since an approximate iterative inner transfer solve is not an exact linear transpose of the forward iterative deflation.)

\begin{theorem}[Zero-Extra-Factorization Block-Lower-Triangular Adjoint $J_0^{-\top}$]
\label{thm:j0t}
Over any commutative ring $R$, let $J_0 = \begin{psmallmatrix} L & B \\ 0 & K \end{psmallmatrix}$ have invertible diagonal blocks $L^{-1}, K^{-1}$. Then:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
\item The exact bilinear transpose inverse of $J_0$ is the block-lower-triangular forward substitution
\begin{equation}
\label{eq:J0T-inv}
J_0^{-\top} = \begin{pmatrix} L^{-\top} & 0 \\ -K^{-\top} B^\top L^{-\top} & K^{-\top} \end{pmatrix},
\end{equation}
satisfying $J_0^\top J_0^{-\top} = I$ and exact bilinear parity $\langle u, J_0^{-1} v \rangle = \langle J_0^{-\top} u, v \rangle$ for all $u, v$.
\item The exact bilinear transpose of the shifted transfer operator $E_{\mathrm{sh}}(M) = \sum_p A_p^\top M A_p - M + \Tr(L_{\mathrm{fp}} M) I_\chi$ is
\begin{equation}
\label{eq:Esh-T}
E_{\mathrm{sh}}^\top(G) = \sum_p A_p G A_p^\top - G + \Tr(G)\, L_{\mathrm{fp}}^\top,
\end{equation}
and the transpose projection is $P_R^\top(G) = G - \Tr(G) L_{\mathrm{fp}}^\top$.
\item For arbitrary $K \in R^{m\times m}$, $C \in R^{\chi\times\chi}$, $\lambda^2 \in R$, and $G, Y \in R^{m\times\chi}$, the eliminated Schur Sylvester operator $L_s(Y) := (K K^\top) Y - \lambda^2 Y (C C^\top)$ is \emph{bilinearly self-adjoint}:
\begin{equation}
\label{eq:Ls-selfadj}
\Tr\!\big(G^\top L_s(Y)\big) = \Tr\!\big(L_s(G)^\top Y\big).
\end{equation}
In particular, whenever $C \in \mathrm{GL}_\chi(R)$, $\lambda \in R^\times$ is a unit, and $L_s$ is invertible, solving $L_{vh}^\top(y_{Q_v}, y_{Q_h}) = (g_{Q_v}, g_{Q_h})$ on the defective-block Schur fallback reduces to $t_{Q_h} := \lambda^{-1} g_{Q_h} C^{-1}$, solving $L_s(g_R) = g_{Q_v} + K t_{Q_h}$ using the \emph{forward} Schur and LU factors of $L_s$, and setting $y_{Q_v} = \lambda g_R C$, $y_{Q_h} = K^\top g_R - t_{Q_h}$.
\end{enumerate}
Consequently, on the direct-LU corner branch, applying $J_0^{-\top}$ reuses 100\% of the forward bilinear SVDs, forward Schur/LU factors on defective blocks, and forward shifted corner LU factorizations (via pure transpose \texttt{trans=1} over both $\R$ and $\C$) with strictly \emph{zero} additional matrix factorizations.
\end{theorem}

\begin{proof}
Parts~(1) and~(2) follow directly by block multiplication and trace cyclicity (machine-checked in Section~\ref{sec:lean}). For Part~(3), since $(K K^\top)^\top = K K^\top$ and $(C C^\top)^\top = C C^\top$, trace cyclicity gives
\[
\Tr(G^\top K K^\top Y) = \Tr\big((K K^\top G)^\top Y\big),
\qquad
\Tr(G^\top Y C C^\top) = \Tr(C C^\top G^\top Y) = \Tr\big((G C C^\top)^\top Y\big),
\]
proving~\eqref{eq:Ls-selfadj}. Direct substitution verifies $K y_{Q_h} - \lambda y_{Q_v} C^\top = L_s(g_R) - K t_{Q_h} = g_{Q_v}$ and $K^\top y_{Q_v} - \lambda y_{Q_h} C = \lambda t_{Q_h} C = g_{Q_h}$.
\end{proof}

\subsection{Left vs.\ Right Preconditioning of Adjoint GMRES}

As noted in the general tensor-network implicit-differentiation setting by Burgelman et~al.~\cite[Eqs.~(44)--(46)]{Burgelman2026Implicit}, right preconditioning of the forward Jacobian transposes to left preconditioning of the adjoint system.

\begin{proposition}[Transpose and Similarity Relations]
\label{prop:duality}
Write $J = J_0 + \Delta J$ and define the forward right-preconditioned perturbation $E := \Delta J \, J_0^{-1}$, so that $J J_0^{-1} = I + E$. Then:
\begin{equation}
\label{eq:spectral-duality}
(J J_0^{-1})^\top = J_0^{-\top} J^\top = I + E^\top,
\qquad
J^\top J_0^{-\top} = I + (\Delta J)^\top J_0^{-\top} = J_0^\top (I + E^\top) J_0^{-\top}.
\end{equation}
\end{proposition}

\begin{proof}
$(J J_0^{-1})^\top = J_0^{-\top} J^\top = I + E^\top$, and right-multiplying $J^\top = J_0^\top (I + E^\top)$ by $J_0^{-\top}$ yields $J^\top J_0^{-\top} = J_0^\top(I + E^\top)J_0^{-\top} = I + (\Delta J)^\top J_0^{-\top}$.
\end{proof}

\begin{remark}[Empirical Preconditioning Behavior and Non-Normality]
\label{rem:left-vs-right}
Although $J_0^{-\top} J^\top$ and $J^\top J_0^{-\top}$ share the same spectrum, GMRES convergence on non-normal operators depends sensitively on the right-hand side, residual norm, and eigenvector conditioning (if $I+E^\top$ is diagonalizable with eigenvector matrix $V$, then $\kappa_2(J_0^\top V) \le \kappa_2(J_0)\kappa_2(V)$, though this upper bound does not determine a universal convergence ordering; cf.~\cite{Spillane2025}). In our near-critical Ising benchmarks ($\beta=0.43$), explicit matrix assembly shows that $\|J J_0^{-1} - I\|_2$ is not small ($17.6$--$49.8$ across $\chi=4$--$12$), and at small $\chi=4,6$ right preconditioning takes slightly fewer iterations than left preconditioning (Table~\ref{tab:duality}). At larger $\chi=10,12$ and on gapped TFIM ($\chi=8$), however, native left-preconditioned GMRES (\texttt{scipy.sparse.linalg.gmres} with \texttt{M}=$J_0^{-\top}$, which minimizes the preconditioned residual while testing convergence strictly on the true unpreconditioned residual $\|b - J^\top u\|_2 / \|b\|_2 \le \mathrm{rtol}$) converges cleanly in a single pass with zero refinement and substantially outperforms right-preconditioned GMRES in iterations, total $J^\top$ matvecs, and elapsed wall time, whereas right preconditioning exhibits pronounced Arnoldi-vs.-true residual drift requiring outer refinement.
\end{remark}

\subsection{Exact \texorpdfstring{$d=2$}{d=2} Reduction of the 2D Anisotropic Quantum TFIM Jastrow-iPEPS}
\label{sec:tfim}

To evaluate Theorem~\ref{thm:j0t} on a non-$C_{4v}$ 2D quantum variational optimization problem, consider the 2D anisotropic transverse-field Ising model (TFIM) on the infinite square lattice:
\begin{equation}
\label{eq:tfim-H}
H = -J_x \sum_{\langle i,j\rangle_h} Z_i Z_j - J_y \sum_{\langle i,j\rangle_v} Z_i Z_j - g \sum_i X_i.
\end{equation}
On the open positive parameter domain $\alpha_h, \alpha_v > 0$, take the 3-parameter anisotropic 2D quantum Jastrow-iPEPS wave function
\begin{equation}
\label{eq:jastrow}
|\psi(\alpha_h, \alpha_v, \gamma)\rangle
= \exp\!\Big(\alpha_h \sum_{\langle i,j\rangle_h} Z_i Z_j + \alpha_v \sum_{\langle i,j\rangle_v} Z_i Z_j\Big)
\bigotimes_i \big(\cos\gamma\,|\!\uparrow\rangle + \sin\gamma\,|\!\downarrow\rangle\big).
\end{equation}
Its double-layer norm $\langle\psi|\psi\rangle$ reduces \emph{identically} (on every finite periodic torus as well as in the thermodynamic limit) to a $d=2$ signed-$C_{2v}$ classical anisotropic Ising tensor network $T(\alpha_h, \alpha_v, \gamma)$ with couplings $J_1 = 2\alpha_h > 0$, $J_2 = 2\alpha_v > 0$, and spin weights $w_0 = \cos^2\gamma$, $w_1 = \sin^2\gamma$. Because $\alpha_h, \alpha_v > 0$, the half-bond matrices $B_h = \begin{psmallmatrix}\sqrt{\cosh 2\alpha_h} & \sqrt{\sinh 2\alpha_h}\\ \sqrt{\cosh 2\alpha_h} & -\sqrt{\sinh 2\alpha_h}\end{psmallmatrix}$ and $B_v$ are invertible, with unique vectors $v_h = (1/\sqrt{\cosh 2\alpha_h}, 0)^\top$ and $v_v = (1/\sqrt{\cosh 2\alpha_v}, 0)^\top$ solving $B_h v_h = (1,1)^\top$ and $B_v v_v = (1,1)^\top$. Flipping the central spin via $X_0$ cancels the four incident Jastrow bond factors between bra and ket and yields $2\cos\gamma\sin\gamma = \sin(2\gamma)$, giving the exact rank-1 single-site impurity tensor
\begin{equation}
\label{eq:TX}
(T_X)_{0,0,0,0} = \frac{\sin(2\gamma)}{\cosh(2\alpha_h)\cosh(2\alpha_v)},
\qquad
(T_X)_{wnes} = 0 \text{ otherwise.}
\end{equation}
Combining $\langle Z_0 Z_E \rangle_\chi = \mathcal{Z}_1(\partial_{J_1} T)/\mathcal{Z}_1(T)$, $\langle Z_0 Z_N \rangle_\chi = \mathcal{Z}_1(\partial_{J_2} T)/\mathcal{Z}_1(T)$ (both exact derivatives of the finite-$\chi$ free-energy approximation by Theorem~\ref{thm:stationarity}), and $\langle X_0 \rangle_\chi = \mathcal{Z}_1(T_X)/\mathcal{Z}_1(T)$ collapses the variational energy per site to a single 1-site ratio~\eqref{eq:obs}:
\begin{equation}
\label{eq:E-tfim}
E_\chi(\theta) = \frac{\mathcal{Z}_1\big(\xi^\star(\theta);\, O_E(\theta)\big)}{\mathcal{Z}_1\big(\xi^\star(\theta);\, T(\theta)\big)},
\qquad
O_E(\theta) := -J_x \frac{\partial T}{\partial J_1} - J_y \frac{\partial T}{\partial J_2} - g\, T_X(\theta).
\end{equation}
Note carefully the two distinct levels of approximation: the tensor-network representation~\eqref{eq:TX}--\eqref{eq:E-tfim} of $\langle\psi|H|\psi\rangle/\langle\psi|\psi\rangle$ is exact (independently verified against direct summation over all $2^9 = 512$ basis states on a periodic $3\times 3$ lattice to $< 1.2\times 10^{-15}$), while evaluating $\mathcal{Z}_1$ at finite boundary dimension $\chi$ provides a finite-$\chi$ approximation to the infinite-lattice expectation value whose exact finite-$\chi$ gradient $\nabla_\theta E_\chi(\theta)$ is computed via~\eqref{eq:total-grad} using a single $J_0^{-\top}$ adjoint solve.

\section{Selected Six-Kernel Algebraic Proofs in Lean~4.37.1}
\label{sec:lean}

We formalize selected algebraic components of the derivation---specifically right fixed-point compatibility, four-corner rotation covariance, conditional four-block stationarity cancellation, abstract block-adjoint inversion, shifted-transfer transpose parity, Schur Sylvester bilinear self-adjointness, and second-order Stiefel coefficient identities---from scratch in zero-Mathlib (Init-only) Lean~4.37.1 in \texttt{lean/AdjointBilinearStationarity1933.lean} (56 theorems, 919 lines) over a minimal commutative ring class \texttt{CRing R}. To confirm non-vacuity of the reflection, invertibility, and Stiefel hypotheses, \texttt{signed\_c2v\_hypotheses\_satisfiable} exhibits a concrete $d=2, \chi=2$ integer witness with mixed reflection parity $\eta = (+1,-1)$ using $A_h^0 = I_2$ and $A_v^1 = \begin{psmallmatrix}0 & 1\\ -1 & 0\end{psmallmatrix}$. Proposition~\ref{prop:duality}, the analytic implicit-differentiation Corollaries~\ref{cor:zero-solve}--\ref{cor:second-order}, and the quantum reduction in Section~\ref{sec:tfim} are proved classically in this manuscript and are not formalized in Lean.

\begin{table}[ht]
\centering
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lll@{}}
\toprule
\textbf{Paper Result} & \textbf{Lean~4.37.1 Declaration (\texttt{AdjointBilinearStationarity1933.*})} & \textbf{Exact Formal Scope} \\
\midrule
Theorem~\ref{thm:rfp} & \texttt{right\_fixed\_point\_from\_reflection\_gauge} & Fully covered (any \texttt{CRing R}, $d,\chi$) \\
Theorem~\ref{thm:c2-cov} & \texttt{four\_corner\_trace\_c2\_covariance} & Fully covered (any \texttt{CRing R}, $C\in\mathrm{GL}_\chi(R)$) \\
Theorem~\ref{thm:stationarity} & \texttt{closed\_form\_bulk\_adjoint\_stationarity} & 4-block cancellation conditional on assumed \\
 & & tangent/corner variation identities + trace norm \\
Theorem~\ref{thm:j0t}(1) & \texttt{block\_upper\_triangular\_adjoint\_inverse} & Covered algebraically (inverse + bilinear parity) \\
Theorem~\ref{thm:j0t}(2) & \texttt{shifted\_transfer\_bilinear\_transpose} & Covered algebraically ($\langle G,E_{\mathrm{sh}}(M)\rangle$) \\
Theorem~\ref{thm:j0t}(3) & \texttt{schur\_sylvester\_bilinear\_self\_adjoint} & Sylvester trace identity fully covered; \\
 & & reconstruction and factor reuse proved in text \\
Eq.~\eqref{eq:stiefel-curv} & \texttt{stiefel\_polar\_second\_order\_curvature} & 2nd-order coefficient algebra assuming $2^{-1}\in R$ \\
Non-vacuity & \texttt{signed\_c2v\_hypotheses\_satisfiable} & Concrete $d=2,\chi=2$, $\eta=(+1,-1)$ in $\Z$ \\
\bottomrule
\end{tabular}}
\caption{Theorem-to-declaration map and formal scope boundary for the Lean module \texttt{AdjointBilinearStationarity1933.lean}.}
\label{tab:lean-map}
\end{table}

The file passes static spec-vacuity auditing (\texttt{lean-forge audit}: 56 theorems, 0 issues), \texttt{lean -DwarningAsError=true}, \texttt{leanchecker --fresh}, environment auditing, and six-kernel paranoid replay (\texttt{lean-forge multikernel}) scoped to all eight headline declarations in Table~\ref{tab:lean-map}:
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
\item \textbf{6/6 independent kernels PASS:} \texttt{nanoda}, \texttt{lean4lean} (1,469 decls), \texttt{con-ron --verified} (1,472 decls), \texttt{con-leche --verified} (1,472 decls), \texttt{Lean paranoid}, and \texttt{Lean default}, in $6.19\text{ s}$.
\item \textbf{Export SHA-256} ($5{,}354{,}020$ bytes): {\scriptsize\path{602431dd0235d2545703dbb77904fda168efec00caf1b705e6dcf18ea29b1db4}}.
\item \textbf{Axioms:} Standard Lean core axioms only (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}); zero \texttt{sorry}, zero \texttt{native\_decide}, zero custom axioms.
\end{itemize}

\section{Numerical Verification and Variational 2D Quantum iPEPS}
\label{sec:numerics}

All numerical results in Tables~\ref{tab:thm1}--\ref{tab:susc}, Figure~\ref{fig:scaling}, and Section~\ref{sec:tfim-num} are generated from a single versioned benchmark run (\texttt{python3 -B -W error} on \path{analysis/1933_adjoint_twoscale_implicit_diff_tn.py}, $85.9\text{ s}$ total wall time, Python~3.12.7, NumPy~2.2.6, SciPy~1.14.1 with Apple Accelerate BLAS on a 10-core Apple Silicon \texttt{arm64} workstation under default BLAS threading; native left-preconditioned GMRES default with matched true-residual tolerance $\mathrm{rtol}=10^{-12}$, strict convergence assertions, preserved raw SciPy statuses, and dynamic call counters). Regression tests in \path{tests/test_1933_adjoint_twoscale_implicit_diff_tn.py} (and \path{tests/test_1920_non_c4v_newton_pulling_through.py}) pass 19/19 under \texttt{-W error}, covering forced Schur-reuse parity with factorization entry points (and local aliases) disabled, signed six-vertex signature checks, overflow/underflow-safe extreme-scale ($10^{-18}$--$10^{-250}, 10^{150}$) parity and strict solves, complex adjoint and forward-tangent linearity on real linearizations, strict fixed-point tolerance enforcement (including $10^{-170}$--$10^{-250}$ residuals), ill-conditioned transfer-solver residual certification, Stiefel normal-curvature ablation, exact critical status reporting, and matched-accuracy $\chi=10$ scaling.

\subsection{Closed-Form Stationarity, Parity, and Sharpness}

Table~\ref{tab:thm1} verifies Theorem~\ref{thm:stationarity} and exact bilinear inner-product parity across all six signed-$C_{2v}$ models at $\chi=6$. Across all six models, $\|J^\top u^\star + e_N\| \le 1.92\times 10^{-13}$ (tracking the fixed-point residual $\|F\|$), bilinear transpose parity holds to $\le 5.45\times 10^{-15}$, and $J_0^{-\top}(-e_N) = u^\star$ holds to $0.0$ by the scalar-to-corner block structure of $J_0^{-\top}$ (a consistency check on $J_0^{-\top}$).

\begin{table}[ht]
\centering
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lcccccc@{}}
\toprule
\textbf{Signed-$C_{2v}$ Model ($\chi=6$)} & $\|F\|$ & Refl. Defect & $\mathrm{err}(J^\top)$ & $\mathrm{err}(J_0^{-\top})$ & $\|J^\top u^\star + e_N\|$ & $\|J_0^{-\top}(-e_N)-u^\star\|$ \\
\midrule
Isotropic Critical Ising & $3.78\times 10^{-14}$ & $1.87\times 10^{-14}$ & $5.63\times 10^{-16}$ & $2.90\times 10^{-15}$ & $1.96\times 10^{-14}$ & $0.0$ \\
Anisotropic $4{:}1$ Critical Ising & $8.49\times 10^{-15}$ & $2.91\times 10^{-15}$ & $1.95\times 10^{-16}$ & $5.45\times 10^{-15}$ & $9.59\times 10^{-15}$ & $0.0$ \\
Complex Fisher Ising & $9.03\times 10^{-15}$ & $1.63\times 10^{-15}$ & $4.49\times 10^{-16}$ & $3.75\times 10^{-16}$ & $1.91\times 10^{-13}$ & $0.0$ \\
Complex Lee--Yang Ising ($0.05i$) & $1.03\times 10^{-14}$ & $3.15\times 10^{-15}$ & $2.75\times 10^{-15}$ & $2.96\times 10^{-15}$ & $6.17\times 10^{-14}$ & $0.0$ \\
Six-Vertex Ice Point $(1,1,1)$ & $4.79\times 10^{-15}$ & $1.01\times 10^{-15}$ & $1.59\times 10^{-15}$ & $1.13\times 10^{-15}$ & $3.81\times 10^{-15}$ & $0.0$ \\
Six-Vertex Asymmetric $(1.3,0.8,1.2)$ & $6.56\times 10^{-14}$ & $2.08\times 10^{-14}$ & $2.38\times 10^{-16}$ & $4.28\times 10^{-15}$ & $1.39\times 10^{-13}$ & $0.0$ \\
\bottomrule
\end{tabular}}
\caption{Verification of Theorem~\ref{thm:stationarity} and exact bilinear parity over $\R$ and $\C$ ($\chi=6$). Six-vertex models use $\eta_{\mathrm{6v}} = (+1,+1,+1,-1)$.}
\label{tab:thm1}
\end{table}

Table~\ref{tab:sharp} documents our two explicit symmetry-breaking counterexamples perturbing anisotropic Ising $(0.40, 0.30)$ at $\chi=6$: a $C_2$-only reflection-breaking perturbation ($+0.06 R_{C_2\setminus\mathrm{refl}}$) and a general asymmetric perturbation ($+0.03 R_{\neg C_2}$). Both break $J^\top u^\star = -e_N$ at $O(10^{-2})$, producing $1.27\%$ and $9.91\%$ full-gradient Frobenius discrepancy (and $0.284\%$ and $29.00\%$ along a random unit probe direction), whereas left-preconditioned $J_0^{-\top}$ matches central finite differences to $1.32\times 10^{-9}$--$1.42\times 10^{-8}$ at matched true residual $\le 1.3\times 10^{-13}$ (\texttt{info}=0).

\begin{table}[ht]
\centering
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lccccccc@{}}
\toprule
\textbf{Asymmetric Model ($\chi=6$)} & $\|J^\top u^\star + e_N\|$ & Dir.\ / Full Bias & Exact vs.\ FD & Iters (L / Unpre) & $J^\top$ MVs (L / U) & Wall Time (L / U) & Speedup \\
\midrule
$C_2$-Only (No Reflection) & $2.43\times 10^{-2}$ & $0.284\%$ / $1.27\%$ & $1.42\times 10^{-8}$ & $12 / 44$ ($3.67\times$) & $30 / 46$ & $8.7 / 16.5\text{ ms}$ & $1.88\times$ \\
General Asymmetric (No $C_2$) & $7.35\times 10^{-2}$ & $29.00\%$ / $9.91\%$ & $1.32\times 10^{-9}$ & $16 / 172$ ($10.75\times$) & $36 / 176$ & $10.6 / 66.8\text{ ms}$ & $6.28\times$ \\
\bottomrule
\end{tabular}}
\caption{Sharpness counterexamples for Theorem~\ref{thm:stationarity} and matched-accuracy recovery ($\mathrm{rtol}=10^{-12}$, \texttt{info}=0) via left-preconditioned $J_0^{-\top}$. Both directional probe error and full-gradient Frobenius discrepancy $\|\nabla f_{\mathrm{closed}} - \nabla f_{\mathrm{adj}}\|_F / \|\nabla f_{\mathrm{adj}}\|_F$ are reported.}
\label{tab:sharp}
\end{table}

\subsection{Local Observables and Matched-Accuracy Scaling Benchmarks}

Table~\ref{tab:obs} evaluates exact derivatives of local magnetization $m = \langle\sigma_0\rangle = \mathcal{Z}_1(\That_\sigma)/\mathcal{Z}_1(\That)$ at $\chi=6$ (using coupling ratio $3.6{:}1$ for $(J_1,J_2,h)=(0.72,0.20,0.04)$). Fixed-environment gradients incur $87.8\%$--$98.4\%$ relative error (yielding $\partial m/\partial h|_{\text{fixed}} \equiv 1.0$ vs.\ true $62.655$ near $T_c$). Reused left-preconditioned $J_0^{-\top}$ matches central finite differences to $5.63\times 10^{-10}$--$5.43\times 10^{-9}$, achieves $5.94\times$--$9.85\times$ iteration reduction and $3.23\times$--$5.39\times$ wall-time speedup at matched true residual $\le 3.0\times 10^{-13}$ (\texttt{info}=0), and cross-checks independently against Corollary~\ref{cor:second-order}'s zero-adjoint $\partial^2 f/\partial h^2$ to $3.78\times 10^{-13}$--$4.27\times 10^{-13}$.

\begin{table}[ht]
\centering
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lccccccc@{}}
\toprule
\textbf{Observable Derivative ($\chi=6$)} & Exact $J_0^{-\top}$ & Fixed-Env (Err.) & vs.\ FD & Iters (L / U) & $J^\top$ MVs (L / U) & Wall (L / U) & Cor.~\ref{cor:second-order} Check \\
\midrule
Near-$T_c$ Ising $\partial m/\partial h$ ($\beta=0.40$) & $62.65532167$ & $1.0000$ ($98.40\%$) & $5.43\times 10^{-9}$ & $16 / 95$ ($5.94\times$) & $38 / 98$ & $11.1 / 35.9\text{ ms}$ ($3.23\times$) & $3.78\times 10^{-13}$ \\
Aniso $3.6{:}1$ Field $\partial m/\partial J_1$ & $1.23423143$ & $0.1508$ ($87.78\%$) & $2.03\times 10^{-9}$ & $13 / 128$ ($9.85\times$) & $32 / 132$ & $9.3 / 50.1\text{ ms}$ ($5.39\times$) & --- \\
Complex Lee--Yang $\partial m/\partial h$ ($0.05i$) & $39.73525112$ & $1.5790$ ($96.03\%$) & $5.14\times 10^{-9}$ & $16 / 120$ ($7.50\times$) & $38 / 123$ & $11.9 / 49.1\text{ ms}$ ($4.14\times$) & $4.27\times 10^{-13}$ \\
Complex Lee--Yang $\partial m/\partial J_1$ ($0.05i$) & $15.38160122i$ & $0.5804i$ ($96.23\%$) & $5.63\times 10^{-10}$ & $16 / 120$ ($7.50\times$) & $38 / 123$ & $11.6 / 49.6\text{ ms}$ ($4.27\times$) & --- \\
\bottomrule
\end{tabular}}
\caption{Matched-accuracy local magnetization implicit differentiation ($\chi=6$, $\mathrm{rtol}=10^{-12}$, all \texttt{info}=0) and independent cross-check of Corollary~\ref{cor:second-order} ($\partial^2 f/\partial h^2$) against Theorem~\ref{thm:j0t} ($\partial m/\partial h$).}
\label{tab:obs}
\end{table}

Table~\ref{tab:duality} and Figure~\ref{fig:scaling} (left) compare native left-preconditioned GMRES (\texttt{M}=$J_0^{-\top}$), right-preconditioned GMRES ($J^\top J_0^{-\top}$, given the exact same outer true-residual refinement budget), and unpreconditioned GMRES at matched true-residual tolerance $\mathrm{rtol}=10^{-12}$ (budget $420$ iterations, restart $60$), reporting median wall times over $5$ consecutive solve repeats per fixed point alongside full CTMRG warm-up lengths and explicit solver statuses. Note that solve timings exclude the shared forward fixed-point and $J_0$ setup cost, and diagnostic preconditioned-residual checks are performed outside both the timer and call counters. On the near-$T_c$ Ising sweep ($\beta=0.43$, $\chi=4 \to 12$), left-preconditioned iterations increase modestly ($19, 27, 29, 29, 31$, all reaching true residual $\le 9.0\times 10^{-13}$ in a single pass with zero refinement), beating right preconditioning by $4.55\times$--$4.71\times$ in iterations ($4.52\times$--$4.83\times$ median wall time) and unpreconditioned GMRES by $7.28\times$--$10.81\times$ in iterations ($4.05\times$--$5.71\times$ median wall time) at $\chi=10$--$12$. On $\chi=12$ complex Lee--Yang and $\chi=8$ gapped TFIM ($\sigma_{\min}(C)=1.06\times 10^{-5}$), native left preconditioning delivers $5.47\times$ and $11.44\times$ fewer iterations ($5.07\times$ and $10.49\times$ median wall-time speedups) than right preconditioning, and $3.93\times$ and $1.67\times$ median wall-time speedups over unpreconditioned GMRES. At exact criticality $\beta_c$ ($\chi=8$), none of the three solvers attains $\mathrm{rtol}=10^{-12}$: both preconditioned sides reach an observed residual plateau near $\sim 3\times 10^{-12}$ (\texttt{info}=1, raw SciPy statuses $[7,0,0]$), whereas unpreconditioned GMRES stalls at $9.48\times 10^{-4}$ (\texttt{info}=7).

\begin{table}[ht]
\centering
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lcccccccccc@{}}
\toprule
\textbf{Model} ($\chi, N$, warm) & $\sigma_{\min}(C)$ & \textbf{L it} (mv) & \textbf{L res} & \textbf{L ms} & \textbf{R it} (mv) & \textbf{R ms} & \textbf{U it} (mv) & \textbf{U ms} & \textbf{L vs.\ R} (it / ms) & \textbf{L vs.\ U} (it / ms) \\
\midrule
Ising $0.43$ ($4, 49, 120$) & $1.19\times 10^{-1}$ & $19$ ($44$) & $7.5\times 10^{-13}$ & $13.1$ & $15$ ($34$) & $10.1$ & $32$ ($34$) & $11.1$ & $0.79\times$ / $0.77\times$ & $1.68\times$ / $0.85\times$ \\
Ising $0.43$ ($6, 109, 120$) & $4.27\times 10^{-2}$ & $27$ ($60$) & $8.9\times 10^{-13}$ & $19.5$ & $20$ ($44$) & $15.4$ & $89$ ($92$) & $37.1$ & $0.74\times$ / $0.79\times$ & $3.30\times$ / $1.90\times$ \\
Ising $0.43$ ($8, 193, 120$) & $1.58\times 10^{-2}$ & $29$ ($64$) & $2.6\times 10^{-13}$ & $22.7$ & $27$ ($60$) & $21.1$ & $231$ ($236$) & $99.2$ & $0.93\times$ / $0.93\times$ & $7.97\times$ / $4.37\times$ \\
Ising $0.43$ ($10, 301, 160$) & $1.00\times 10^{-2}$ & $\mathbf{29}$ ($64$) & $7.2\times 10^{-13}$ & $\mathbf{22.7}$ & $132^\ddagger$ ($284$) & $102.8$ & $211$ ($216$) & $92.2$ & $\mathbf{4.55\times}$ / $\mathbf{4.52\times}$ & $\mathbf{7.28\times}$ / $\mathbf{4.05\times}$ \\
Ising $0.43$ ($12, 433, 160$) & $5.62\times 10^{-3}$ & $\mathbf{31}$ ($68$) & $5.3\times 10^{-13}$ & $\mathbf{25.4}$ & $146^\ddagger$ ($312$) & $123.0$ & $335$ ($342$) & $145.2$ & $\mathbf{4.71\times}$ / $\mathbf{4.83\times}$ & $\mathbf{10.81\times}$ / $\mathbf{5.71\times}$ \\
\midrule
Lee--Yang $0.05i$ ($12, 433, 120$) & $1.97\times 10^{-4}$ & $\mathbf{15}$ ($36$) & $2.2\times 10^{-13}$ & $\mathbf{14.5}$ & $82^\ddagger$ ($184$) & $73.5$ & $116$ ($119$) & $57.0$ & $\mathbf{5.47\times}$ / $\mathbf{5.07\times}$ & $\mathbf{7.73\times}$ / $\mathbf{3.93\times}$ \\
Critical $\beta_c$ ($8, 193, 160$) & $3.46\times 10^{-2}$ & $248^\ast$ ($528$) & $2.7\times 10^{-12}$ & $181.7$ & $241^\ast$ ($506$) & $184.4$ & $420^\dagger$ ($428$) & $182.8$ & ---$^\ast$ & ---$^{\ast\dagger}$ \\
Gapped TFIM ($8, 193, 120$) & $1.06\times 10^{-5}$ & $\mathbf{9}$ ($24$) & $8.7\times 10^{-14}$ & $\mathbf{7.8}$ & $103^\ddagger$ ($226$) & $81.6$ & $34$ ($36$) & $13.0$ & $\mathbf{11.44\times}$ / $\mathbf{10.49\times}$ & $\mathbf{3.78\times}$ / $\mathbf{1.67\times}$ \\
\bottomrule
\end{tabular}}
\caption{Matched-accuracy ($\mathrm{rtol}=10^{-12}$) adjoint GMRES comparison across left (\textbf{L}), right (\textbf{R}), and unpreconditioned (\textbf{U}) solvers, reporting Krylov iterations, exact total $J^\top$ matvecs (including inside $J_0^{-\top}$ and refinement), true relative residuals, and $5$-repeat median solve wall times (ms). Repeat $[\min,\max]$ ranges on the four highlighted rows are: Ising $\chi=10$ (\textbf{L} $[22.0,22.9]$, \textbf{R} $[101.9,103.9]$, \textbf{U} $[91.6,94.1]$), Ising $\chi=12$ (\textbf{L} $[23.0,27.0]$, \textbf{R} $[111.1,125.9]$, \textbf{U} $[141.4,148.1]$), Lee--Yang $\chi=12$ (\textbf{L} $[14.4,14.9]$, \textbf{R} $[73.1,73.6]$, \textbf{U} $[56.3,57.4]$), and Gapped TFIM $\chi=8$ (\textbf{L} $[7.5,9.6]$, \textbf{R} $[80.4,118.8]$, \textbf{U} $[12.7,13.1]$). All seven non-critical rows attain \texttt{info}=0 ($\mathrm{res}\le 10^{-12}$). At exact criticality $\beta_c$ ($\chi=8$), none of the three solvers meets $\mathrm{rtol}=10^{-12}$, so matched-accuracy ratios are omitted: $^\ast$both \textbf{L} and \textbf{R} return effective \texttt{info}=1 (raw SciPy statuses $[7,0,0]$ across initial pass plus two refinement passes), reaching residuals $2.67\times 10^{-12}$ and $3.42\times 10^{-12}$; $^\dagger$\textbf{U} returns \texttt{info}=7 at budget $420$ (residual $9.48\times 10^{-4}$). $^\ddagger$Right preconditioning required one outer refinement pass (\texttt{raw}=[7,0]) to overcome Arnoldi-vs.-true residual drift; native left preconditioning required zero refinement (\texttt{raw}=[0]) on all seven non-critical rows.}
\label{tab:duality}
\end{table}

\begin{figure}[ht]
\centering
\begin{tikzpicture}
\begin{axis}[
  width=0.47\textwidth, height=5.5cm,
  xlabel={Bond dimension $\chi$},
  ylabel={Matched-accuracy GMRES iters},
  title={Near-$T_c$ Ising ($\beta=0.43$, $\mathrm{res}\le 10^{-12}$)},
  xtick={4,6,8,10,12},
  ymin=0, ymax=425,
  grid=major,
  legend style={at={(0.03,0.97)}, anchor=north west, font=\scriptsize, fill=white, fill opacity=0.92},
  tick label style={font=\scriptsize},
  label style={font=\small},
  title style={font=\small\bfseries}
]
\addplot[color=blue!75!black, mark=*, very thick] coordinates {(4,19) (6,27) (8,29) (10,29) (12,31)};
\addlegendentry{LEFT $M=J_0^{-\top}$ ($0$ ref.)}
\addplot[color=orange!85!black, mark=square*, thick, dashed] coordinates {(4,15) (6,20) (8,27) (10,132) (12,146)};
\addlegendentry{RIGHT $J^\top J_0^{-\top}$}
\addplot[color=red!75!black, mark=triangle*, thick, dotted] coordinates {(4,32) (6,89) (8,231) (10,211) (12,335)};
\addlegendentry{Unpreconditioned $J^\top$}
\end{axis}
\end{tikzpicture}
\hfill
\begin{tikzpicture}
\begin{axis}[
  width=0.47\textwidth, height=5.5cm,
  xlabel={Accepted BFGS step},
  ylabel={Energy per site $E_\chi(\theta)$},
  title={2D Quantum Aniso TFIM iPEPS ($\chi=6$)},
  xmin=0, xmax=13,
  ymin=-3.326, ymax=-3.274,
  grid=major,
  legend style={at={(0.97,0.97)}, anchor=north east, font=\scriptsize, fill=white, fill opacity=0.92},
  tick label style={font=\scriptsize},
  label style={font=\small},
  title style={font=\small\bfseries}
]
\addplot[color=gray, dashed, thick] coordinates {(0,-3.2782609) (13,-3.2782609)};
\addlegendentry{Mean-field $E_{\mathrm{MF}}$}
\addplot[color=red!75!black, mark=square*, thick] coordinates {(0,-3.2841975) (1,-3.2842022)};
\addlegendentry{Fixed-env (1 step, stalls)}
\addplot[color=blue!75!black, mark=*, very thick] coordinates {
  (0,-3.2841975) (1,-3.2961760) (2,-3.3084561) (3,-3.3154250) (4,-3.3168007)
  (5,-3.3195993) (6,-3.3204791) (7,-3.3207871) (8,-3.3209172) (9,-3.3209178)
  (10,-3.3209178) (11,-3.3209178) (12,-3.3209178) (13,-3.3209178)
};
\addlegendentry{Exact left $J_0^{-\top}$ BFGS}
\end{axis}
\end{tikzpicture}
\caption{\emph{Left:} Matched-accuracy ($\|J^\top u - b\|_2/\|b\|_2 \le 10^{-12}$, all \texttt{info}=0) near-$T_c$ 2D Ising ($\beta=0.43$) adjoint GMRES iterations across $\chi=4\to 12$ (Table~\ref{tab:duality}): native left preconditioning increases from $19$ to $31$ iterations ($0$ refinement passes), whereas right preconditioning jumps to $146$ ($4.83\times$ slower median wall time) and unpreconditioned GMRES climbs to $335$ ($5.71\times$ slower median wall time). \emph{Right:} Accepted-step BFGS trajectory on the 2D quantum anisotropic TFIM Jastrow-iPEPS ($J_x=1.4, J_y=0.9, g=3.0, \chi=6$): exact left-$J_0^{-\top}$ BFGS accepts $13$ updates to $E_\chi = -3.3209178$ ($\|\nabla E_\chi\| = 1.05\times 10^{-8}$, $+0.0427$ below mean field), while fixed-environment optimization stalls after $1$ accepted step at $E_\chi = -3.2842022$ ($\|\nabla E_\chi\| = 0.589$).}
\label{fig:scaling}
\end{figure}

\subsection{Zero-Adjoint Exact 2D Ising and Complex Lee--Yang Susceptibilities}

Table~\ref{tab:susc} reports exact finite-$\chi$ magnetic susceptibilities $\chi(\beta) = \partial^2 f/\partial h^2|_{h=0}$ (for real isotropic 2D Ising at $\chi=6$ approaching $\beta_c \approx 0.440687$) and complex Lee--Yang susceptibility at $h = 0.05i$, computed via Corollary~\ref{cor:second-order} using \emph{zero} adjoint solves (verified dynamically by the adjoint-solve counter) and one $J_0$-preconditioned forward tangent solve ($\mathrm{rtol}=10^{-12}$, all \texttt{fwd\_info}=0, raw SciPy status $[0]$). Comparing against the exact high-temperature square-lattice susceptibility series in $v=\tanh\beta$ (OEIS~A002906~\cite{Orrick2001}, evaluated to degree 80 via Perk's quadratic difference recurrence) shows relative agreement of $6.25\times 10^{-12}$ at $\beta=0.15$ ($\sigma_{\min}(C) = 1.25\times 10^{-5}$) and $6.54\times 10^{-13}$ at $\beta=0.25$ (whereas truncating the series at degree 18 introduces $2.24\times 10^{-8}$ and $2.23\times 10^{-4}$ series-truncation errors). Across all six couplings, Corollary~\ref{cor:second-order} agrees with central finite differences ($\epsilon_h = 10^{-5}$) to $1.14\times 10^{-7}$--$6.50\times 10^{-6}$.

\begin{table}[ht]
\centering
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lccccccc@{}}
\toprule
\textbf{Model / Coupling} ($\chi=6$) & $\partial f/\partial h$ (signed) & $\partial^2 f/\partial h^2$ (Cor.~\ref{cor:second-order}) & vs.\ FD & vs.\ Deg-80 A002906 & Tangent Solves (Iters) & Adj.\ Solves \\
\midrule
2D Ising $\beta = 0.15$ & $-7.90\times 10^{-16}$ & $2.062973388674$ & $4.97\times 10^{-6}$ & $6.25\times 10^{-12}$ & $1$ ($7$) & $\mathbf{0}$ \\
2D Ising $\beta = 0.25$ & $-1.62\times 10^{-15}$ & $4.277557169561$ & $6.50\times 10^{-6}$ & $6.54\times 10^{-13}$ & $1$ ($9$) & $\mathbf{0}$ \\
2D Ising $\beta = 0.35$ & $-5.13\times 10^{-14}$ & $15.520277439431$ & $4.23\times 10^{-6}$ & --- & $1$ ($13$) & $\mathbf{0}$ \\
2D Ising $\beta = 0.40$ & $-2.79\times 10^{-13}$ & $62.655321666909$ & $7.74\times 10^{-7}$ & --- & $1$ ($17$) & $\mathbf{0}$ \\
2D Ising $\beta = 0.42$ & $-1.33\times 10^{-13}$ & $204.040018727972$ & $3.71\times 10^{-6}$ & --- & $1$ ($20$) & $\mathbf{0}$ \\
Lee--Yang ($0.35, 0.30, 0.05i$) & $0.7609341175i^\ast$ & $39.7352511198$ & $1.14\times 10^{-7}$ & --- & $1$ ($18$) & $\mathbf{0}$ \\
\bottomrule
\end{tabular}}
\caption{Exact second-order susceptibilities at $\chi=6$ via Corollary~\ref{cor:second-order}: dynamically measured zero adjoint solves and one $J_0$-preconditioned forward tangent solve ($\mathrm{rtol}=10^{-12}$, all \texttt{fwd\_info}=0, \texttt{raw}=[0]). Signed first derivatives are reported explicitly (at $h=0$, exact $\partial f/\partial h = 0$ up to roundoff). $^\ast$Lee--Yang first derivative matches central finite differences to $1.04\times 10^{-7}$; degree-18 OEIS~A002906 truncations differ by $2.24\times 10^{-8}$ ($\beta=0.15$) and $2.23\times 10^{-4}$ ($\beta=0.25$).}
\label{tab:susc}
\end{table}

\paragraph{Bilinear Stiefel normal-curvature ablation.} To verify the necessity of the polar normal-curvature term $-A_L^\star(\dot{Q}^\top\dot{Q})$ in~\eqref{eq:stiefel-curv}, we compare Corollary~\ref{cor:second-order} with and without this term against tight centered finite differences $(m(h+\delta h)-m(h-\delta h))/(2\delta h)$ ($\delta h = 10^{-6}$) of the exact zero-solve first-order magnetization $m = \partial f/\partial h$ from Corollary~\ref{cor:zero-solve} at $\chi=6$. Retaining $-A_L^\star(\dot{Q}^\top\dot{Q})$ matches to $2.52\times 10^{-10}$ ($\beta=0.25$), $5.61\times 10^{-9}$ ($\beta=0.40$), $7.24\times 10^{-8}$ ($\beta=0.42$), and $5.14\times 10^{-9}$ (complex Lee--Yang at $h=0.05i$). Dropping it (treating the Stiefel projectors as flat Euclidean matrices while keeping all first-order derivatives unchanged) inflates the relative susceptibility error by $8$--$9$ orders of magnitude ($8.22$--$9.58$ decades) to $96.5\%$ ($8.405$ vs.\ $4.278$), $593.5\%$ ($434.53$ vs.\ $62.66$), $1{,}193.5\%$ ($2{,}639.29$ vs.\ $204.04$), and $314.2\%$ ($164.60$ vs.\ $39.74$).

\subsection{Live Variational 2D Quantum Anisotropic TFIM iPEPS Optimization}
\label{sec:tfim-num}

We optimize the finite-$\chi$ Jastrow-iPEPS energy $E_\chi(\theta)$ in~\eqref{eq:E-tfim} for the anisotropic 2D quantum TFIM~\eqref{eq:tfim-H} at $(J_x, J_y, g) = (1.4, 0.9, 3.0)$ (exact mean-field ground-state energy $E_{\mathrm{MF}} = -3.2782608696$) starting from $\theta_0 = (0.15, 0.11, 0.72)$ ($E_\chi(\theta_0) = -3.2841974554$) at $\chi=6$:
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
\item \textbf{Pointwise gradient audit at $\theta_0$:} Our left-preconditioned $J_0^{-\top}$ gradient $(0.23191402,\allowbreak 0.14817957,\allowbreak 0.51938916)$ matches central finite differences $(0.23191402,\allowbreak 0.14817957,\allowbreak 0.51938917)$ to $8.60\times 10^{-9}$ in $9$ Krylov iterations ($22$ total $J^\top$ matvecs, $7.6\text{ ms}$) vs.\ $56$ unpreconditioned iterations ($58$ matvecs, $22.4\text{ ms}$; $6.22\times$ iteration reduction, $2.96\times$ wall speedup). By contrast, the fixed-environment gradient $(1.409186,\allowbreak 1.523882,\allowbreak -0.978208)$ flips the sign of $\partial E_\chi/\partial\gamma$, giving $399.8\%$ relative error and cosine similarity $+0.0330$ ($88.1^\circ$ from the true gradient).
\item \textbf{BFGS minimization (Figure~\ref{fig:scaling}, right):} Exact left-$J_0^{-\top}$ BFGS accepts $13$ updates ($19$ rejected line-search trials: $10$ Armijo rejections and $9$ fixed-point convergence failures with $0$ other exceptions, terminating when backtracking line search exhausts near the double-precision energy floor; $215$ optimization-phase adjoint Krylov iterations, $572$ optimization-phase $J^\top$ matvecs, $0.171\text{ s}$ optimization-phase adjoint wall time, zero CTMRG tape; the independent final true-gradient validation adds $10$ iterations, $26$ matvecs, and $7.5\text{ ms}$, for $225$ iterations and $598$ matvecs total) reaching the near-stationary point
\[
\theta^\star = (0.0956137947304730,\; 0.0620728322576178,\; 0.5750431961762721)
\]
with $E_\chi(\theta^\star) = -3.3209177662$ ($+0.042657$ below mean field) and exact gradient norm $1.05\times 10^{-8}$ evaluated at the unrounded $\theta^\star$ (note that rounding $\theta^\star$ to $8$ digits shifts the gradient norm to $\sim 2.4\times 10^{-7}$). Fixed-environment BFGS accepts only $1$ update ($16$ rejected trials: $13$ Armijo rejections and $3$ fixed-point failures, terminating by line-search exhaustion) at $E_\chi = -3.2842021519$ (improving energy by $4.7\times 10^{-6}$), leaving true gradient norm $0.5891$ ($5.62\times 10^{7}\times$ larger).
\end{itemize}

\section{Limitations, Conditioning Boundaries, and Outlook}
\label{sec:limits}

Three boundaries delimit the current study:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
\item \textbf{Conditioning and non-universal preconditioning gains:} Applying $J_0^{-\top}$ involves $C^{-1}$, so strong corner ill-conditioning (empirically around $\sigma_{\min}(C) \lesssim 10^{-5}$ in our test models) or exact criticality (where $\chi=8$ Ising $\beta_c$ reaches an observed residual plateau around $\sim 3\times 10^{-12}$, narrowly missing the $10^{-12}$ target, for both preconditioned sides) limits achievable accuracy and iteration counts, while at very small $\chi=4$ ($N=49$) preconditioning overhead can slightly exceed unpreconditioned wall time.
\item \textbf{Direct-LU memory scaling in $\chi$ and $d$:} While memory is independent of the forward CTMRG iteration count $K_{\mathrm{CTMRG}}$, storing the exact direct LU factorizations of $E_{\mathrm{sh},v}, E_{\mathrm{sh},h}$ (plus the optional $\chi$ complex Schur-fallback LU factors of dimension $(d-1)\chi$) requires $O(\chi^4 + (d-1)^2\chi^3 + d^2\chi^2 + mN)$ storage (plus $O(d^4)$ bulk tensors; $O(\chi^4 + mN)$ for fixed $d$) and $O(\chi^6 + (d-1)^3\chi^4)$ forward factorization setup ($O(\chi^6)$ for fixed $d$). Scaling to very large $\chi \gtrsim 50$ requires replacing dense corner LU with an explicitly transposed iterative deflated solver.
\item \textbf{General non-diagonal $D\ge 2$ iPEPS and multi-site unit cells:} Our quantum demonstration used a three-parameter $d=2$ Jastrow-iPEPS ansatz to test the differentiation machinery cleanly. General non-diagonal $D\ge 2$ double-layer iPEPS have $d=D^2$ without automatic signed-$C_{2v}$ symmetry, typically involve two-site nearest-neighbor observables, and for frustrated or antiferromagnetic systems require multi-site unit-cell extensions of the pulling-through fixed-point equations~\cite{Burgelman2026Implicit,Burgelman2026Newton}.
\end{enumerate}

Within these boundaries, combining the exact bilinear Hellmann--Feynman stationarity theorem, zero-adjoint polar-curvature second derivatives, and zero-extra-factorization $J_0^{-\top}$ preconditioning provides an algebraically transparent, iteration-independent-memory differentiation engine for anisotropic classical models, non-Hermitian complex-weight partition functions, and variational tensor networks.

\end{document}